\documentclass[11pt]{article}
\usepackage[margin=1.1in]{geometry}
\usepackage{amsmath,amsthm,amssymb}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={Global quartic stability for the third moment of halving chords},
  pdfauthor={Yiheng Fang}
}

\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\T}{\mathbb T}
\newcommand{\R}{\mathbb R}
\newcommand{\av}[1]{\left\langle #1\right\rangle}
\newcommand{\HH}{\mathcal H}
\newcommand{\eps}{\varepsilon}
\DeclareMathOperator{\osc}{osc}
\allowdisplaybreaks[1]

\title{Global quartic stability for the third moment\\of halving chords}
\author{Yiheng Fang\thanks{New York University. ORCID: 0009-0002-0607-1355.}}
\date{}

\begin{document}
\maketitle

\begin{abstract}
For a closed unit-speed Lipschitz plane curve \(\gamma\) of length
\(2\pi\), let \(M_3\) be the mean of
\(\bigl|\tfrac12(\gamma(s+\pi)-\gamma(s))\bigr|^3\).
We prove that \(1-M_3\ge
d^4/25\,000\,000\), where \(d\) is the distance in normalized \(L^2\)
from the tangent to the tangents of once-traversed unit circles.
The power four is optimal even for smooth curves arbitrarily close to
a circle. We first show that for every anti-periodic \(1\)-Lipschitz
map \(x\) on the same parameter circle, the deficit in the third
moment of \(|x|\) controls the fourth power of its oscillation.
We integrate a quantitative inverse-branch comparison to obtain this
bound and then recover the tangent by a Fourier estimate.
\end{abstract}

\section{Introduction}

A halving chord joins two points that divide a closed curve into arcs
of equal length. On the unit circle every such chord has length two.
We ask how much the third moment of these lengths decreases when the
tangent departs from a circular tangent.

Write \(\T=\R/(2\pi\mathbb Z)\) and
\(\av{f}=(2\pi)^{-1}\int_0^{2\pi}f(s)\,ds\).
Let \(\gamma:\T\to\R^2\) be Lipschitz with \(T=\gamma'\) and
\(|T|=1\) almost everywhere. Set
\[
 x(s)=\frac{\gamma(s+\pi)-\gamma(s)}2,\qquad
 r(s)=|x(s)|,\qquad M_p(\gamma)=\av{r^p}\quad(p>0).
\]
With \(\|f\|_2^2=\av{|f|^2}\), define
\[
 d(\gamma)=\inf_{Q\in O(2)}
       \big\|T(s)-Q(\cos s,\sin s)\big\|_2 .
\]
The orthogonal group allows both orientations and all initial phases.

\begin{theorem}\label{thm:main}
Every such curve satisfies
\begin{equation}\label{eq:main}
  1-M_3(\gamma)\ \ge\ \frac{d(\gamma)^4}{25\,000\,000}.
\end{equation}
For \(0<\sigma<4\), no positive constant \(c\) gives
\(1-M_3(\gamma)\ge c\,d(\gamma)^\sigma\) for all such curves.
\end{theorem}

We have made no attempt to optimize the constant. The estimate holds
without assumptions on simplicity, curvature or uniform proximity to
a circle. It also gives a quantitative proof of the endpoint of the
following mean-chord inequality.

\begin{corollary}\label{cor:critical}
For \(0<p\le3\) one has \(M_p(\gamma)\le1\), with equality precisely
for unit circles traversed once. For every \(p>3\) there are smooth
closed unit-speed curves arbitrarily close in \(C^\infty\) to a unit
circle for which \(M_p(\gamma)>1\). Thus the global critical exponent
for halving chords is three.
\end{corollary}

\subsection*{Related results}
Exner, Harrell and Loss \cite[Proposition 2.1 and Theorem 2.2]{EHL}
proved the mean-chord inequality for \(0<p\le2\) at every fixed arc
separation. Schubr \cite{Schubr} proved the centroidal moment
conjecture of Dietze, Kachmar and Lotoreichik
\cite[Conjecture 1.4]{DKL}. For halving chords, Corollary 1.2
of \cite{Schubr} gives the qualitative inequality through \(p=3\)
and the equality classification. Proposition 5.2 of the same preprint
gives sharpness above three.

The connection with the centroid is particularly direct for a curve
\(\Gamma\) of length \(L\) parametrized by arclength with
\(\Gamma(t+L/2)=2o-\Gamma(t)\). Integration shows that \(o\) is
the arclength centroid. For
\(\gamma(s)=(2\pi/L)(\Gamma(Ls/(2\pi))-o)\) we have \(x=-\gamma\),
so the moment in \cite[(1.7)]{DKL} becomes
\[
 \frac{(2\pi)^p}{L^{p+1}}\int_0^L|\Gamma(t)-o|^p\,dt
 =\av{|\gamma|^p}=M_p(\gamma).
\]
The radial graphs in \cite[Theorem 1.3(ii)--(iii) and Proposition 5.6]{DKL}
have this symmetry because a half-turn preserves their polar speed
and negates their position. That work gives local maximality along
the perturbations considered there for \(0<p<3\) and counterexamples
for \(p>3\). Remark 5.7 of \cite{DKL} identifies the degeneracy of the
second variation at \(p=3\) in the second radial harmonic. For general
curves the midpoints of the halving chords can vary with \(s\).

The notes of blakestone-x \cite{B1,B2} correct the local antipodal
threshold reported in \cite[Theorem 2]{EFH}. We explain the discrepancy
in Section~\ref{sec:variation}. At the endpoint, \cite[\S\S 1--3]{B2}
gives a local stability estimate under a smallness assumption in
\(L^\infty\) on the tangent perturbation. In suitable coordinates and
after a parameter shift, the tangent angle is
\(s+\eps\cos 2s+h(s)\), with \(h\) orthogonal to the constant and
second harmonics. The local deficit controls \(\eps^4+\|h\|_2^2\),
which implies a local quartic bound since
\(d^2\le\eps^2/2+\|h\|_2^2\).

Small deficit alone allows large changes of tangent on short arcs.
Identify the plane with \(\mathbb C\) and reverse the sign of \(e^{is}\)
on \([0,\rho)\) and \([\pi,\pi+\rho)\), where \(0<\rho<\pi\).
The new tangent is anti-periodic, so its primitive is closed. Each
interval of length \(\pi\) meets the reversed arcs in total length
\(\rho\). Thus \(x\) changes by at most \(\rho\), and \(M_3\to1\)
as \(\rho\downarrow0\). At each jump the one-sided limits are opposite
unit vectors. Their squared distances to any unit vector sum to four,
so continuity of each circular tangent gives an essential supremum
distance of at least \(\sqrt2\).

\subsection*{The radial estimate}
The half-chord map satisfies \(x(s+\pi)=-x(s)\) and
\(|x'|=|T(s+\pi)-T(s)|/2\le1\) almost everywhere. We use only
these two properties in the main geometric step.

\begin{proposition}\label{prop:radial}
Let \(x:\T\to\R^2\) be Lipschitz with \(x(s+\pi)=-x(s)\) and
\(|x'|\le1\) almost everywhere. For \(r=|x|\) one has
\begin{equation}\label{eq:radial}
  1-\av{r^3}\ \ge\ \frac{(\osc r)^4}{10\,000},
  \qquad \osc r=\max_{\T}r-\min_{\T}r.
\end{equation}
\end{proposition}

Lemma~\ref{lem:variation} compares the radial and angular variation
on a half-period.
We retain an explicit remainder in Schubr's inverse-branch comparison
\cite[Lemmas 4.2--4.3]{Schubr}. In Lemma~\ref{lem:integral} we integrate
this remainder in a parameter determined by the extreme radii.
This gives \eqref{eq:radial} directly for each admissible map.
The oscillation bound then limits how far the cubic moment can exceed
the quadratic moment. A Fourier gap for the latter recovers the
distance to a circular tangent.

\section{Radial and angular variation}\label{sec:geometry}

Let \(x\) satisfy the hypotheses of Proposition~\ref{prop:radial} and
put \(a=\min r\), \(b=\max r\) and \(\Delta=b-a\).
The radius is \(\pi\)-periodic, and
\begin{equation}\label{eq:size}
 2r(s)=|x(s+\pi)-x(s)|\le\pi .
\end{equation}
If \(a>0\), write \(x=re^{i\theta}\) on any interval \(J\) of
length \(\pi\). Indeed, for \(v=x/r\) the function \(\bar v v'\)
is purely imaginary almost everywhere. Integrating
\(\theta'=\operatorname{Im}(\bar v v')\) from a suitable initial
angle gives a Lipschitz lift since \((ve^{-i\theta})'=0\) almost
everywhere. The endpoint angles differ by an odd multiple of \(\pi\).
Consequently
\begin{equation}\label{eq:angle}
 \int_J|\theta'|\,ds\ge\pi,\qquad
 (r')^2+r^2(\theta')^2=|x'|^2\le1\quad\text{a.e.}
\end{equation}
If \(a=b>0\), these inequalities imply \(a\le1\), proving
\eqref{eq:radial}. The case \(a=b=0\) is immediate.

Assume \(a<b\). Choose \(C\) so that \(f_C(t)=Ct-t^4\) takes the
same value \(j\) at the extreme radii. Explicitly,
\[
 C=\frac{b^4-a^4}{b-a},\qquad
 j=f_C(a)=f_C(b)=ab(a^2+ab+b^2).
\]
The maximum of \(f_C\) on \([0,\infty)\) is
\(Y=3\lambda^4\) at \(\lambda=(C/4)^{1/3}\). Thus
\(a<\lambda<b\), \(0\le j<Y\), and \(t(C-t^3)\ge j\) on \([a,b]\).
Define
\[
 h(t)=\sqrt{(C-t^3)^2-j^2/t^2},\qquad
 F(C,j)=2\int_a^b h(t)\,dt .
\]
When \(j=0\) take \(h(t)=C-t^3\) on all of \([0,b]\).

\begin{lemma}\label{lem:variation}
One has
\begin{equation}\label{eq:variation}
 \pi\bigl(C-\av{r^3}\bigr)\ge\pi j+F(C,j).
\end{equation}
\end{lemma}

\begin{proof}
For \(a>0\), the vector \((h(r),j/r)\) has length \(C-r^3\).
Taking its scalar product with \((|r'|,r|\theta'|)\) in
\eqref{eq:angle} gives
\[
 C-r^3\ge h(r)|r'|+j|\theta'|.
\]
If \(a=0\), then \(j=0\) and \(C-r^3\ge h(r)|r'|\) since
\(|r'|\le1\). Start \(J\) at a minimum of \(r\). It ends at a
minimum and contains a maximum. Split \(J\) at such a maximum.
On each part, integrating \(h(r)|r'|\) gives at least
\(\int_a^b h(t)\,dt\), the absolute change of a primitive of \(h\)
composed with \(r\). The angular term, when present, contributes at
least \(\pi j\). Now use \(\int_J r^3\,ds=\pi\av{r^3}\).
\end{proof}

To see the precision needed in \eqref{eq:variation}, observe that a
bound \(F(C,j)/\pi\ge Y-j\) would give
\[
 1-\av{r^3}\ge 1-C+Y=(\lambda-1)^2(3\lambda^2+2\lambda+1).
\]
This lower bound vanishes at \(\lambda=1\) even when \(a<b\).
We will gain a term of order \((Y-j)^2/Y\) that controls \(\Delta^4\).

\section{A quantitative inverse-branch comparison}

Scaling \(t=\lambda q\) gives \(f_C(\lambda q)=\lambda^4(4q-q^4)\).
For \(0\le u\le3\), denote the nonnegative roots of \(4q-q^4=u\)
by \(\alpha(u)\le1\le\beta(u)\), counted with multiplicity at \(u=3\).
Write \(w(u)=\beta(u)-\alpha(u)\).

\begin{lemma}\label{lem:width}
For \(0<u<3\) one has
\begin{equation}\label{eq:excess}
 R(u):=\sqrt{9-u^2}\,(-w'(u))\ge 1+\frac{u(3-u)}{500}.
\end{equation}
Moreover, \(w(u)^2\le\frac43(3-u)\) for \(0\le u\le3\).
\end{lemma}

With \(W(y)=w(3y)\), the comparison
\(-W'(y)>1/\sqrt{1-y^2}\) in \cite[Lemma 4.2]{Schubr} reads
\(R(3y)>1\). We use the root parametrization and factorization of
\cite[(16)--(21)]{Schubr}, keeping the factors that vanish at \(u=0,3\)
to estimate the excess over one.

\begin{proof}
The identity
\(3-4q+q^4=(q-1)^2(q^2+2q+3)\) puts both roots within
\(\sqrt{(3-u)/3}\) of one, giving the width bound.
For \(0<u<3\), set \(t=(\alpha+\beta)/2\).
Subtracting the root equations gives
\((\alpha+\beta)(\alpha^2+\beta^2)=4\), so
\(\alpha\beta=2t^2-1/t\). Since
\(u=\alpha\beta(\alpha^2+\alpha\beta+\beta^2)\), we obtain
\[
 w=2\sqrt{1/t-t^2},\qquad
 u=4t^4-1/t^2,\qquad 2^{-1/3}<t<1 .
\]
Differentiation gives
\[
 -w'(u)=\frac{t^{3/2}(1+2t^3)}
               {2(8t^6+1)\sqrt{1-t^3}} .
\]
Put
\[
 \begin{aligned}
 H(t)={}&1+6t+7t^2-2t^3-4t^4+18t^5\\
        &{}+36t^6+16t^7-16t^8-8t^9 .
 \end{aligned}
\]
In the notation of \cite{Schubr}, \(Q(2t)=64H(t)\). Expanding gives
\begin{align*}
 &4t(8t^6+1)^2(1-t^3)(R(u)^2-1)\\
 &\quad=\bigl(9t^4-(4t^6-1)^2\bigr)(1+2t^3)^2
          -4t(8t^6+1)^2(1-t^3)\\
 &\quad=(1-t)^2(2t^2+1)^2(2t^3-1)H(t).
\end{align*}
Using \(3-u=(1-t^2)(2t^2+1)^2/t^2\) and
\(u=(2t^3-1)(2t^3+1)/t^2\), we find
\begin{equation}\label{eq:quotient}
 \frac{R(u)^2-1}{u(3-u)}
 =\frac{t^3 H(t)}
 {4(8t^6+1)^2(1+t+t^2)(1+t)(2t^3+1)} .
\end{equation}
Since \(t<1\), we have \(7t^2-2t^3-4t^4\ge t^2\),
\(16t^7-16t^8\ge0\), and \(36t^6-8t^9\ge28t^6\). Hence
\[
 H(t)\ge1+6t+t^2+18t^5+28t^6\ge54t^6 .
\]
Also \(8t^6+1\le9t^3\) by \((8t^3-1)(t^3-1)\le0\).
The right side of \eqref{eq:quotient} is therefore at least
\[
 \frac{54t^9}{4\cdot81t^6\cdot3\cdot2\cdot3}
 =\frac{t^3}{108}\ge\frac1{216}.
\]
For \(0\le v\le9/4\) one has \((1+v/500)^2\le1+v/216\).
Taking \(v=u(3-u)\) and using \(R(u)>0\) proves \eqref{eq:excess}.
\end{proof}

\subsection*{Integration at fixed level}
We vary the coefficient of the linear term in \(f_C\) while holding
the common endpoint value \(j\) fixed.

\begin{lemma}\label{lem:integral}
With the notation of Section~\ref{sec:geometry} and \(\eta=3/8000\),
\begin{equation}\label{eq:integral}
 \frac{F(C,j)}{\pi}\ge Y-j+\frac{3\eta}{2Y}(Y-j)^2 .
\end{equation}
\end{lemma}

\begin{proof}
For \(D\ge0\), let
\[
 f_D(t)=Dt-t^4,\qquad \ell=(D/4)^{1/3},\qquad
 y=\max_{t\ge0}f_D(t)=3\ell^4 .
\]
Then \(y=j\) at \(D_0=4(j/3)^{3/4}\).
For fixed \(t>0\), the inequality \(f_D(t)>j\) holds exactly when
\(D>t^3+j/t\). This lower limit is at least \(D_0\), since there
the maximum of \(f_D\) is at least \(j\). On the indicated ray,
\[
 \frac{\partial}{\partial D}\frac{\sqrt{f_D(t)^2-j^2}}{t}
 =\frac{f_D(t)}{\sqrt{f_D(t)^2-j^2}} .
\]
The primitive vanishes at the lower limit. Its derivative has an
integrable inverse square root singularity there for \(j>0\) and
equals one on the ray for \(j=0\). Integrating the derivative over
those \(D\in[D_0,C]\) with \(f_D(t)>j\) gives \(h(t)\) on \((a,b)\)
and zero elsewhere. Thus Tonelli's theorem gives
\begin{equation}\label{eq:tonelli}
 \begin{aligned}
 F(C,j)&=\int_{D_0}^C P(D,j)\,dD,\\
 P(D,j)&=2\int_{\{t>0:\, f_D(t)>j\}}
          \frac{f_D(t)}{\sqrt{f_D(t)^2-j^2}}\,dt .
 \end{aligned}
\end{equation}

For \(D>D_0\) put \(z=j/\ell^4=3j/y\), so \(0\le z<3\).
Scale \(t=\ell q\) and substitute \(u=4q-q^4\) on each monotone
branch. The two densities add to \(\alpha'(u)-\beta'(u)=-w'(u)\).
With \(u(v)=\sqrt{z^2+(9-z^2)v}\), this yields
\begin{equation}\label{eq:period}
 \frac{P(D,j)}{\ell}
 =2\int_z^3\frac{u(-w'(u))}{\sqrt{u^2-z^2}}\,du
 =\int_0^1\frac{R(u(v))}{\sqrt{v(1-v)}}\,dv .
\end{equation}
The last equality uses \(2u\,du=(9-z^2)\,dv\). The substitutions
hold by improper limits, also at \(z=0\), since \eqref{eq:quotient}
shows that \(R\) is bounded up to both endpoints. For \(0<z<3\)
the quantity in \eqref{eq:period} is \(2I(z/3)\) in the notation
of \cite[Lemma 4.3]{Schubr}.

For \(0<v<1\), we have \(u(v)\ge3\sqrt v\ge3v\) and
\[
 3-u(v)=\frac{(3-z)(3+z)(1-v)}{3+u(v)}
 \ge \tfrac12(3-z)(1-v).
\]
Inserting \eqref{eq:excess} into \eqref{eq:period} gives
\begin{align*}
 \frac{P(D,j)}{\ell}
 &\ge\int_0^1\frac{dv}{\sqrt{v(1-v)}}
    +\frac{3(3-z)}{1000}\int_0^1\sqrt{v(1-v)}\,dv\\
 &=\pi\bigl(1+\eta(3-z)\bigr),
\end{align*}
where \(v=\sin^2\theta\) evaluates the two integrals.
Since \(dy/dD=\ell\), \eqref{eq:tonelli} now gives
\[
 \frac{F(C,j)}{\pi}
 \ge\int_j^Y\left(1+3\eta\frac{y-j}{y}\right)dy
 \ge Y-j+\frac{3\eta}{2Y}(Y-j)^2 .
\]
Here \((y-j)/y=1\) for \(j=0\) and \(y>0\).
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:radial}]
It remains to consider \(a<b\). Combining \eqref{eq:variation} and
\eqref{eq:integral} gives
\begin{align*}
 1-\av{r^3}
 &\ge 1-4\lambda^3+3\lambda^4+\frac{3\eta}{2Y}(Y-j)^2\\
 &=(\lambda-1)^2(3\lambda^2+2\lambda+1)
   +\frac{\eta}{2}\lambda^4(3-j/\lambda^4)^2 .
\end{align*}
The extreme radii are \(\lambda\alpha(j/\lambda^4)\) and
\(\lambda\beta(j/\lambda^4)\). Thus Lemma~\ref{lem:width} gives
\(\Delta^4\le(16/9)\lambda^4(3-j/\lambda^4)^2\).
It follows that \(1-\av{r^3}\ge(9\eta/32)\Delta^4\), and
\(9\eta/32=27/256\,000>1/10\,000\).
\end{proof}

\section{From the radius to the tangent}

Return to the half-chord map of \(\gamma\). In complex notation set
\(c_n=\av{T(s)e^{-ins}}\) for \(n\in\mathbb Z\).
Closure gives \(c_0=0\), and Parseval's identity gives
\(\sum_n|c_n|^2=1\). The operator
\[
 x(s)=(\HH T)(s)=\frac12\int_0^\pi T(s+t)\,dt
\]
has multiplier \(i/n\) for odd \(n\), zero for nonzero even \(n\),
and \(\pi/2\) at zero. Thus, writing \(E=\sum_{|n|\ne1}|c_n|^2\),
we have
\begin{equation}\label{eq:gap}
 M_2=\sum_{n\text{ odd}}\frac{|c_n|^2}{n^2}\le1-\frac89 E .
\end{equation}
The modes \(1\) and \(-1\) represent opposite orientations.
The speed constraint prevents them from both being large when \(E\)
is small.

\begin{lemma}\label{lem:modes}
One has \(d^2\le34E\).
\end{lemma}

\begin{proof}
The comparison tangents are \(\xi e^{is}\) and \(\xi e^{-is}\)
with \(|\xi|=1\). Maximizing the real inner product over \(\xi\) gives
\begin{equation}\label{eq:distance}
 d^2=2-2A,\qquad
 A=\max\{|c_1|,|c_{-1}|\},\qquad B=\min\{|c_1|,|c_{-1}|\}.
\end{equation}
Put \(U=c_1e^{is}+c_{-1}e^{-is}\). The Fourier coefficient of
\(|U|^2\) at frequency two is \(c_1\overline{c_{-1}}\), whereas
that of \(|T|^2=1\) vanishes. Hence
\[
 AB\le\av{\bigl||U|^2-|T|^2\bigr|}
 \le\|U-T\|_2(\|U\|_2+\|T\|_2)\le2\sqrt E .
\]
If \(A\ge1/2\), then \(B^2\le16E\) and
\(d^2\le2(1-A^2)=2(E+B^2)\le34E\).
If \(A<1/2\), then \(E=1-A^2-B^2>1/2\) and \(d^2\le2<4E\).
\end{proof}

\begin{proof}[Proof of the estimate in Theorem~\ref{thm:main}]
Write \(\delta=1-M_3\) and \(\mu=\av{r}\).
Proposition~\ref{prop:radial} gives \(0\le\delta\le1\) and
\(\Delta^2\le100\sqrt\delta\). By \eqref{eq:gap},
\(\mu^2\le M_2\le1\), so \(\mu^3\le M_2\). Expanding about the mean
eliminates the linear term and gives
\[
 M_3=\mu^3+\av{(r-\mu)^2(r+2\mu)} .
\]
By \eqref{eq:size}, \(r,\mu\le\pi/2\). Also
\(\av{(r-\mu)^2}\le\av{(r-(a+b)/2)^2}\le\Delta^2/4\).
Consequently \(M_3\le M_2+(3\pi/8)\Delta^2\). Lemma~\ref{lem:modes}
and \eqref{eq:gap} imply
\begin{align*}
 d^2&\le34\cdot\frac98(1-M_2)
 \le34\cdot\frac98\left(\delta+\frac{3\pi}{8}\Delta^2\right)\\
 &\le34\cdot\frac98\left(1+100\cdot\frac{3\pi}{8}\right)\sqrt\delta
 \le5000\sqrt\delta .
\end{align*}
Squaring proves \eqref{eq:main}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:critical} for \(0<p\le3\)]
If \(M_3=1\), then \(d=0\). By \eqref{eq:distance}, \(T\) agrees
almost everywhere with a circular tangent. Integration gives
\(\gamma(s)=o+Q(\sin s,-\cos s)\) for some \(o\in\R^2\) and
\(Q\in O(2)\). These curves have \(r\equiv1\).
For \(0<p<3\), concavity gives \(M_p\le M_3^{p/3}\le1\), and
\(M_p=1\) forces \(M_3=1\).
\end{proof}

\section{Sharpness and the second variation}\label{sec:variation}

Consider the family from \cite[\S 2]{B1} and
\cite[Proposition 5.2]{Schubr},
\[
 T_\eps(s)=e^{i(s+\eps\cos 2s)},\qquad
 \gamma_\eps(s)=\int_0^s T_\eps(t)\,dt,\qquad \eps\in\R .
\]
The tangent has unit length and is anti-periodic, so the curves
close exactly and converge in \(C^\infty\) to \(\gamma_0\) as
\(\eps\to0\). The cubic fourth-order coefficient for this family
is contained in \cite[\S 2]{B2}. We include the calculation to
compare the deficit with \(d^4\).

\begin{proposition}\label{prop:sharp}
For each fixed \(p>0\),
\begin{equation}\label{eq:taylor}
 M_p(\gamma_\eps)=1+\frac{p(p-3)}9\eps^2+O_p(\eps^4).
\end{equation}
At \(p=3\) one has
\begin{equation}\label{eq:limit}
 1-M_3(\gamma_\eps)=\frac{34}{225}\eps^4+O(\eps^6),\qquad
 \lim_{\eps\to0}\frac{1-M_3(\gamma_\eps)}{d(\gamma_\eps)^4}
 =\frac{136}{225}.
\end{equation}
\end{proposition}

\begin{proof}
Since \(c_1\to1\) and \(c_{-1}\to0\), the maximum in
\eqref{eq:distance} is \(|c_1|\) for small \(|\eps|\).
Translation by \(\pi/2\) changes the sign of \(\cos 2s\), so
\(c_1=\av{e^{i\eps\cos 2s}}\) is real and even in \(\eps\). Thus
\begin{equation}\label{eq:dexp}
 c_1=1-\eps^2/4+O(\eps^4),\qquad
 d(\gamma_\eps)^2=\eps^2/2+O(\eps^4).
\end{equation}
Put \(q=e^{2is}\) and
\[
 Z(\eps)=\frac{\HH T_\eps}{ie^{is}},\qquad V_\eps=|Z(\eps)|^2 .
\]
Since \(Z(0)=1\), the function \(V_\eps^{p/2}\) has a Taylor
expansion to any fixed order with uniform remainder in \(s\) near
\(\eps=0\). Its average is even because
\(T_\eps(s+\pi/2)=iT_{-\eps}(s)\).

Expanding \(\cos^k 2s=2^{-k}(q+q^{-1})^k\) and applying the odd
Fourier multipliers of \(\HH\), we find that the coefficient of
\(\eps^k\) in \(Z(\eps)\) is
\begin{equation}\label{eq:coeff}
 Z_k=\frac{i^k}{2^k k!}
     \sum_{m=0}^k\binom{k}{m}\frac{q^{k-2m}}{1+2(k-2m)} .
\end{equation}
Write \(V_\eps=1+\sum_{k=1}^4 L_k\eps^k+O(\eps^5)\).
The formula \(L_k=\sum_{m=0}^k Z_m\overline{Z_{k-m}}\) gives
\[
 L_1=\frac{2i}{3}(q-q^{-1})=-\frac43\sin 2s,\qquad
 L_2=-\frac29-\frac1{15}(q^2+q^{-2}).
\]
Thus \(\av{L_1^2}=8/9\) and \(\av{L_2}=-2/9\).
The quadratic coefficient in \(\av{V_\eps^{p/2}}\) is
\[
 \frac p2\av{L_2}+\frac{p(p-2)}8\av{L_1^2}
 =\frac{p(p-3)}9 ,
\]
proving \eqref{eq:taylor}. For the next even coefficient,
\eqref{eq:coeff} gives
\begin{align*}
 L_3&=-\frac{4i}{15}(q-q^{-1})-\frac{4i}{315}(q^3-q^{-3}),\\
 L_4&=\frac2{75}+\frac4{315}(q^2+q^{-2})+\frac1{945}(q^4+q^{-4}).
\end{align*}
Taking the constant powers of \(q\) in the requisite products gives
\begin{align*}
 \av{L_4}&=\frac2{75}, & \av{L_1L_3}&=-\frac{16}{45},
 & \av{L_2^2}&=\frac{118}{2025},\\
 \av{L_1^2L_2}&=-\frac{56}{405}, & \av{L_1^4}&=\frac{32}{27}.
\end{align*}
Hence the coefficient of \(\eps^4\) in \(M_3\) is
\[
 \av{\frac32L_4+\frac38(2L_1L_3+L_2^2)
       -\frac3{16}L_1^2L_2+\frac3{128}L_1^4}
 =-\frac{34}{225}.
\]
This agrees with \(J=-1/2+3/10+11/225\) in \cite[\S 2]{B2} at
halving separation and zero added fourth harmonic. Evenness and
\eqref{eq:dexp} give \eqref{eq:limit}.
\end{proof}

\begin{proof}[Completion of the proofs of Theorem~\ref{thm:main}
and Corollary~\ref{cor:critical}]
By Proposition~\ref{prop:sharp} and \eqref{eq:dexp}, the ratio
\((1-M_3(\gamma_\eps))/d(\gamma_\eps)^\sigma\) tends to zero
for every \(0<\sigma<4\). For \(p>3\), the quadratic coefficient
in \eqref{eq:taylor} is positive, so \(M_p(\gamma_\eps)>1\) for
all sufficiently small nonzero \(\eps\).
\end{proof}

\subsection*{The factor of two in the second variation}
For length \(2\pi\), Exner, Fraas and Harrell
\cite[Theorem 2, (7)]{EFH} report \(p_c(\pi)=5/2\). The discrepancy
in the relative weights of the second-variation terms was identified
in \cite[\S 2]{B1}. See also the comparison in
\cite[(28)--(29)]{Schubr}. We trace the factor to the rearrangement
of the second term of \cite[(6)]{EFH}. The page and equation numbers
here refer to the first arXiv version.

At separation \(u=\pi\) the functional in \cite{EFH} is
\(2\pi\,2^p M_p\). Rotating \(T_\eps\) by \(e^{-i\eps}\) makes its
initial angle zero, with angle function \(s+\eps(\cos 2s-1)\).
In the convention of \cite[(1)--(2)]{EFH}, the variation of the
angle derivative is therefore \(g(s)=-2\sin 2s\), a pure second mode.

For general smooth \(g\) let \(S_\eps(s)\) be the squared length of
the unscaled chord over \([s,s+u]\) for the angle
\(s+\eps\int_0^s g(\tau)\,d\tau\). Integrating the scalar products
of tangents gives
\[
 S_\eps(s)=\int_s^{s+u}\!\int_s^{s+u}
 \cos\left(w-v+\eps\int_v^w g(\tau)\,d\tau\right)dw\,dv .
\]
Thus \(I_s=-\left.\partial_\eps^2 S_\eps(s)\right|_{\eps=0}\)
has the two representations
\begin{align*}
 I_s&=\int_s^{s+u}\!\int_s^{s+u}
       \cos(w-v)\left(\int_v^w g(\tau)\,d\tau\right)^2dw\,dv\\
    &=4\int_s^{s+u}d\tau\int_\tau^{s+u}d\tau'\,g(\tau)g(\tau')
       \int_s^\tau dv\int_{\tau'}^{s+u}dw\,\cos(w-v).
\end{align*}
Indeed, symmetry in \(v,w\) gives a factor two upon restriction to
\(v<w\). The square of the integral over \([v,w]\) gives a second
factor two upon restriction to \(v<\tau<\tau'<w\). The first display
on page 7 of \cite{EFH} has prefactor two for these ordered limits.

For the second mode above and \(u=\pi\), one has \(S_\eps=4V_\eps\).
With primes denoting derivatives in \(\eps\) at zero,
\[
 \av{(S'_0)^2}=16\av{L_1^2}=16\cdot\frac89,\qquad
 \av{I_s}=-8\av{L_2}=\frac{16}{9}.
\]
Halving \(I_s\) alone replaces \(\av{L_2}\) by \(-1/9\) and leaves
\(\av{L_1^2}\) unchanged. The resulting quadratic coefficient would be
\[
 -\frac{p}{18}+\frac{p(p-2)}9=\frac{p(p-5/2)}9 .
\]
This accounts for the reported value. With both symmetry factors the
coefficient vanishes at three, in agreement with \eqref{eq:taylor}.
The global estimate \eqref{eq:main} establishes maximality at that
degenerate exponent.

\bibliographystyle{plain}
\bibliography{refs}
\end{document}